\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,graphicx}
\usepackage{microtype}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\DeclareMathOperator{\rank}{rank}
\newcommand{\CS}{\mathcal C}
\newcommand{\RR}{\mathbb R}
\newcommand{\Span}{\operatorname{span}}

\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{https://doi.org/#1}}}
\newcommand{\subhead}[1]{\par\smallskip\noindent\textit{#1.}\enspace\ignorespaces}
\title{Common contrast subspaces under partially observed coordinate loss}
\author{Geng Chen\\[-1pt]\small Submitting contributor}
\date{}
\hypersetup{pdftitle={Common contrast subspaces under partially observed coordinate loss},pdfauthor={Geng Chen}}

\begin{document}
\maketitle
\begin{abstract}
Several units must retain common linear contrasts of different vectors before all missing coordinates are known. We determine the minimum dimensions of continuous summaries. We then require the reported space to be as close as possible to a fixed target in chordal distance for each loss pattern. Separate optimal choices for different local observations can conflict. We compute the largest additional dimension required by a single rule relative to the separate optima. When the hidden loss budget is positive and the visible projection retains positive rank, this worst-case cost is the sum of the hidden budget and the visible rank deficit. Otherwise it vanishes. For two units with at most one loss each, we reduce the minimum-budget approximation problem for at least two contrasts to optimization over two nested subspaces. For three strata we express the minimax excess loss one dimension below full storage in terms of a directional covering constant. We solve all budgets for two rank-three designs.
\end{abstract}

\begin{quote}
\end{quote}

\section{Introduction}
Suppose two units retain three linear scores each from a four-dimensional space of comparisons. Each can evaluate three independent contrasts, yet only two directions may be shared. Which two survive depends on both choices. In a repeated-measures experiment a common contrast must assign exactly the same weights to conditions for each participant. The data vectors can be entirely different. This creates a subspace design problem when the units must act before all missing coordinates are known.

The timing constraint matters. Consider a one-pass recorder that must overwrite a buffer before a later unit finishes. A list of lost coordinates may cost very little to transmit once it exists. It cannot affect an earlier irreversible choice. We study this conditional model without assuming that a particular experiment required it. If all units can wait, they can agree on the nearest surviving panel and send its scores directly. The one-pass penalty then vanishes. All counts below exclude the metadata that identify the losses.

How many more scores must a unit retain because its choice must work with the other units' choices? Without a preference among panels, a common ordered basis attains all separate minima (Theorem~\ref{thm:main}). For a prescribed target, require the closest attainable panel at each complete pattern. A projected target that loses rank can be completed in different ways. The same completion must serve every local observation consistent with that pattern. In one example, three local observations each cost three scores in isolation. Under a single rule at least one costs five. Proposition~\ref{prop:intersect} computes the separate minima. Theorem~\ref{prop:ties} gives a sharp worst-case formula for the extra cost of coordination.

When the budget precludes a closest panel, we minimize the additional loss caused by compression. Theorem~\ref{thm:geo} computes the optimum one summary below full storage in a three-stratum design. Theorem~\ref{thm:flag} reduces the minimum-budget problem for two units to a pair of nested subspaces, even when their local rules differ. Section~\ref{sec:examples} gives two spaces with identical dimensions and budgets but different optima at every intermediate budget.

\section{Recovering common linear scores}\label{sec:model}

Consider finitely many units. Let \(P\) be a finite set of planned cells, \(K\) a full-row-rank \(d\times |P|\) matrix and \(\CS\) its row space. We call the set of lost cells a mask. A unit may be a participant or an independently processed data block. Weight vectors are identified with their transposes when used as rows. Unit \(i\) has unrestricted cell means \(y_i\) on \(P\setminus D_i\). Write \(\omega=(D_1,\ldots,D_n)\) for a possible loss pattern, \(D=\bigcup_i D_i\), and
\[
 \CS(B)=\{w\in\CS:w|_B=0\},\qquad
 \dim\CS(B)=d-\rank K_{:,B}.
\]
An identical linear comparison is evaluable for all units exactly when \(w\in\CS(D)\). Indeed, an absent mean could change freely if it had nonzero weight. Conversely, weights supported on the intersection can be evaluated everywhere. This use of estimability is classical \cite{byar,lenth}. Circuits also describe the sensitivity of designs to removed runs \cite{robust}. Here we ask which comparisons remain recoverable after a further reduction of the data.

\subhead{What is counted}
Fix a finite family of patterns. The analyst eventually knows \(\omega\). At export, unit \(i\) sees a signal \(s_i(\omega)\) determining its own losses and possibly other losses. For each signal the unit sends a prescribed number \(k_i\) of real values (possibly signal-dependent) by a continuous function of its own observed means. There is no exchange of outcome data before export, no feedback and no other outcome-dependent message. The count excludes pattern metadata, indices specified by the design and numerical precision. In particular, this is a real-dimension model.

For a fixed signal, stack all compatible requests as rows of a single matrix. For linear encoders, Proposition~\ref{prop:span} specializes the linear fusion theorem of Luo and Tsitsiklis \cite[Theorem~2.1]{luo} to one sender with unrestricted inputs. The dimension argument parallels Hirsch \cite[Theorem~4.1]{hirsch}. Charpenay et al.\ \cite[Theorem~4]{char} use the same grouping of compatible requests for discrete zero-error computation. Lalitha et al.\ \cite{lalitha} optimize a superspace of a fixed target for finite-field sources. Zero-error coordination \cite{zero} allows a set of admissible outputs at each input. Here we choose a common space for each pattern and pay the dimension of the resulting span at each signal.

We call an \(a\)-dimensional coefficient space a panel. A public rule assigns a panel \(W_\omega\subseteq\CS(D)\) and an ordered basis to every pattern, using no outcomes. The analyst must recover the corresponding \(a\) scores for each unit, for all observed vectors. The rule itself may be designed. If it has already been specified, the next result gives its exact cost.

\begin{proposition}[Cost of a fixed rule]\label{prop:span}
At each attainable signal \(z\), the least export length for unit \(i\) is
\[
 \dim B_{i,z},\qquad B_{i,z}=\sum_{\omega:s_i(\omega)=z}W_\omega .
\]
For fixed-length messages, take the maximum over \(z\).
\end{proposition}
\begin{proof}
All rows in this span vanish at the same local losses. Exporting values on a basis suffices. Conversely two inputs giving the same message must agree on every required score in every compatible pattern. Hold the other inputs fixed separately in each pattern. The difference between the two inputs must then annihilate \(B_{i,z}\). Restriction to the row span in observed coordinates makes the encoder injective. A continuous injection into a smaller Euclidean space is impossible by invariance of dimension \cite{tao}. No continuity of the decoder is needed.
\end{proof}

\subsection{A sharp bound with common vulnerable cells}
Let \(U\subseteq P\) be the same for every unit. Allow all combinations of \(D_i\subseteq U\) with \(|D_i|\le t_i\), where the \(t_i\) are nonnegative integers. Unit \(i\) sees exactly the masks indexed by a fixed set \(J_i\) containing \(i\). Define
\[
 T=\sum_j t_j,\qquad u_i=\sum_{j\notin J_i}t_j,\qquad
 h=\dim\CS(U).
\]
Here \(u_i\) counts the loss budget hidden from unit \(i\). Overlapping losses are allowed. No stochastic independence is assumed.

\begin{theorem}[Minimum export lengths]\label{thm:main}
Let \(1\le a\le d\). A common panel is feasible precisely when \(h\ge a\) or \(T\le d-a\). Whenever feasible, every unit can simultaneously attain its own least possible length
\[
 \boxed{\displaystyle
 k_i^*=\begin{cases}a & h\ge a,\\ a+u_i & h<a.\end{cases}}
\]
The length is necessary at every attainable local signal. The target rule can be the same for all choices of the visibility sets \(J_i\).
\end{theorem}
\begin{proof}
The maximum lost rank is \(\min(T,d-h)\). A set of this many independent columns from \(U\) can be distributed within the individual limits. This proves feasibility. If \(h\ge a\), a fixed panel in \(\CS(U)\) works and Proposition~\ref{prop:span} proves minimality.

Suppose \(h<a\). Fix a local signal with visible loss union \(V\), and write \(B=B_{i,z}\), \(s=\dim B\ge a\). Then \(B\subseteq\CS(V)\). Restriction of \(B\) to \(U\setminus V\) has kernel of dimension at most \(h\). If \(s<a+u_i\), choose \(s-a+1\le u_i\) independent columns of that restriction in any basis of \(B\). Their loss can be assigned among unseen units. In this completion the dimension of available targets in \(B\) is at most \(a-1\), a contradiction. Proposition~\ref{prop:span} gives the lower bound.

Order the basis of \(\CS\) once. Let \(F_j\) be the span of its first \(j\) rows, with \(F_0=0\). At unit \(i\), take the first \(j_i\) for which \(F_{j_i}\cap\CS(V)\) has dimension \(a+u_i\). It exists because \(|V|\le T-u_i\) and \(d\ge a+T\). Dimensions increase by at most one at a step. Send scores on a basis of this intersection.

After all losses are known, take the first \(j_*\) for which \(F_{j_*}\cap\CS(D)\) has dimension \(a\). At each \(j_i\) the unseen losses cost at most \(u_i\) further dimensions. Hence \(j_*\le j_i\) for every \(i\). The common target space is contained in every transmitted space. Linear recombination completes the proof.
\end{proof}

\subhead{Why the construction works together}
A different choice of basis at every unit can attain the requested local lengths and still lose a common direction. Ordering the rows once ensures that the first globally adequate prefix fits inside every locally adequate prefix. No unit needs to know what the other units have seen.

\subhead{An ordered elimination algorithm}
Fix a row order before inspecting any observations. A contrast has the form \(x^{\mathsf T}K\). Given a visible loss union \(V\), reduce \(K_{:,V}^{\mathsf T}\) to row echelon form with leftmost pivots. List its null vectors by increasing free index, each with one free entry equal to one and the remainder zero. The pivot entries are determined by the equations. A vector with free index \(j\) is zero beyond \(j\), so the first \(k\) vectors span the first feasible prefix of dimension \(k\). Signs can be reversed by a public convention.

For \(h<a\), take the first \(a+u_i\) such vectors as the rows of \(A_i\) at unit \(i\), and the first \(a\) vectors for the full loss union as rows of \(G\). For \(h\ge a\), use the same \(a\) rows computed at \(U\) throughout. The export and recovery equations are
\[
 z_i=A_iK y_i,\qquad R_i A_i=G,\qquad R_i z_i=GK y_i .
\]
Only nonzero-weight entries are read. The identities use implicit zero padding of \emph{weights}. The submatrix of \(A_i\) on its chosen free indices \(H_i\) is diagonal with entries \(\pm1\). Therefore \(R_i=G_{:,H_i}((A_i)_{:,H_i})^{-1}\), where \((A_i)_{:,H_i}\) denotes those columns of \(A_i\). The analyst reconstructs every matrix from masks and the public order.

\subhead{Numerical and scientific choices}
For curve-valued means use the same operation at every time point on a common grid with a common mask. For floating-point implementation one can replace the local and global cell-weight rows by orthonormal bases \(Q_i,Q\) of the same subspaces. Then \(R_i=QQ_i^{\mathsf T}\) and \(R_iR_i^{\mathsf T}=I_a\). Recombination has operator norm one in these coordinates. This property does not control noise in the means or the rescaling to a named contrast.

\subhead{When additional information helps}
Unless \(a\) fixed directions survive, revealing one more unit's mask before export saves its entire budget in the worst-case length, even when the revealed mask is empty. If a unit observes all earlier masks in an ordering, the total length is \(na+\sum_{j=1}^n(j-1)t_j\) in the nontrivial regime. Exchanging two adjacent units shows that larger budgets should come first when order is free and this count is the objective.

For a prescribed panel \(W\), robust recovery requires \(W\subseteq\CS(U)\) if \(T>0\). No additional storage can repair a missing mean that has nonzero weight in that panel. Conversely the panel itself can be sent if it survives. If only some directions of a desired space \(E\) survive, placing a basis of \(E\) first in the ordered basis preserves \(E\cap\CS(D)\) whenever \(\dim E\le a\) in the nontrivial regime. A different requirement is to approximate the whole target space.

\section{Nearest panels and their local costs}\label{sec:metric}
Let \(E\subseteq\CS\) be a designated \(a\)-dimensional space, \(H=\CS(D)\) the space still available, and \(W\subseteq H\) a reported \(a\)-plane. Use orthogonal projectors \(P_L\) in the original cell coordinates. For a matrix \(Q\) whose columns are an orthonormal basis of \(E\), the squared chordal loss \cite{chs} splits as
\begin{align*}
 \ell(E,W)&=a-\operatorname{tr}(P_EP_W)=\tfrac12\|P_E-P_W\|_F^2\\
 &=\underbrace{\|(I-P_H)Q\|_F^2}_{\text{unavoidable given the losses}}
 +\underbrace{\|(P_H-P_W)Q\|_F^2}_{\text{excess }\Delta(H,W)} .
\end{align*}
The residuals are orthogonal. The first term is the squared chordal distance from \(E\) to the set of \(a\)-planes in \(H\) \cite{ye,mag}. The second records the effect of requiring compatible choices across patterns. Zero excess is possible precisely when \(W\) contains the projected space \(P_H E\). If its dimension drops, add arbitrary orthogonal directions in \(H\) to reach \(a\). The added directions have zero overlap with \(E\).

This metric treats the original cells as equally weighted and the target directions symmetrically. It is invariant to orthonormal changes of basis. It is sensitive to a change of scale of the cell axes. It measures neither sampling variance nor bias in a physiological effect. Frame and fusion-frame results \cite{holmes,fusion} study robust reconstruction after erasures of measurements of a common vector. Here each unit holds an independent input in the algebraic sense and the selected comparison is shared.

\subsection{The cost of retaining a nearest panel}\label{sec:nearest}
Fix one unit and one attainable signal. Write \(M=\CS(V)\), \(m=\dim M\) and \(F=P_M E\). Suppose all cells are vulnerable and the possible further losses are precisely the sets \(L\subseteq P\setminus V\) of size at most \(u\). Put \(H_L=\CS(V\cup L)\) and assume \(m\ge a+u\). Define
\[
 R=\sum_{|L|\le u}P_{H_L}E .
\]
We minimize the length at this signal over rules with zero excess. Other signals have no length cap. All patterns in the model are assumed feasible.

\begin{proposition}[Exact local cost]\label{prop:intersect}
The least length is \( \max\{a+u,\dim R\}\). For \(u=1\), let \(S\) be the union of the supports of vectors in \(F\). Then
\[
 R=\Span\{P_M e_j:j\in S\},\qquad
 M\cap R^\perp=\{g\in M:g|_S=0\}.
\]
\end{proposition}
\begin{proof}
The compatible span \(B\) contains \(R\) by the zero-excess condition. The completion with no further loss requires \(s=\dim B\ge a\). If \(s<a+u\), erasing \(s-a+1\) independent coordinate columns of a row basis of \(B\) leaves fewer than \(a\) dimensions. These columns are outside \(V\). This contradicts feasibility within \(B\).
Conversely, extend \(R\) inside \(M\) to dimension \(\max\{a+u,\dim R\}\). Its intersection with each \(H_L\) has dimension at least \(a\) and contains \(P_{H_L}E\). Complete that projection to an \(a\)-plane in the intersection, even when the projection is zero. Proposition~\ref{prop:span} gives the cost.

For one loss, put \(v_j=P_M e_j\). For each \(f\in F\) and \(j\) with \(f_j\ne0\),
\[
 f-P_{H_{\{j\}}}f=\frac{f_j}{\|v_j\|^2}v_j.
\]
Both terms on the left belong to \(R\), since \(P_{H_L}P_M=P_{H_L}\). Conversely \(f=\sum_{j\in S} f_j v_j\), and losing any cell outside \(S\) leaves \(F\) fixed. Orthogonality within \(M\) gives the second identity.
\end{proof}

\subhead{The dimension boundary}
For \(u=1\) and \(m\ge a+2\), full length is necessary exactly when no nonzero vector of \(M\) avoids \(S\). In particular, for \(a=1\) and \(m\ge3\), every target line in \(M\) requires full length if and only if every two nonzero vectors of \(M\) have intersecting supports. This is the complement property of the projected coordinate vectors \cite[Theorem~2.8]{phase}. A partition into two nonspanning sets gives orthogonal witnesses to the two spans with disjoint supports, and conversely.

At \(m=a+1\) the budget bound alone forces full length. For instance, take \(a=1\) and \(M=\Span(f,g)\) with
\(f=(1,-1,0,0)\), \(g=(0,0,1,-1)\).
For target \(\Span(f)\), losing cell 1 leaves only \(\Span(g)\). The projection is zero, although \(f\) uses two cells. Completing the projection requires the second score. The support condition is therefore unnecessary at this boundary.

\subsection{One rule for all signals}\label{sec:joint}
A rank-deficient projection can be completed in several ways. One completion may be cheap at one signal and expensive at another. The next theorem quantifies the worst possible cost of making these choices jointly.

Use the model of Theorem~\ref{thm:main} with \(U=P\) and \(T\le d-a\).
Include the unit index in each signal \(z\). Write \(k_z\) for the dimension of its compatible span under a rule \(\mathcal W=(W_\omega)_\omega\), and \(k_z^{\rm loc}=\max\{a+u,\dim R\}\) for the minimum in Proposition~\ref{prop:intersect}. For any set of losses \(B\) put
\[
 r_B=d-\dim\CS(B),\qquad q_B=a-\dim P_{\CS(B)}E.
\]
At a signal with visible union \(V\), set \(q=q_V\). Thus \(q\) measures the loss of target rank \emph{before} any hidden masks are revealed.

Fix integers \(a\ge1,\ u\ge0,\ 0\le q\le a\). In each design select a nonempty signal set \(\mathcal S\) sharing these \(u,q\). Define
\[
 \Gamma(a,u,q)=\sup_{\text{design},\,\mathcal S}\ 
 \min_{\mathcal W}\ \max_{z\in\mathcal S}\bigl(k_z-k_z^{\rm loc}\bigr).
\]
The rule must have zero excess everywhere. Only the selected signals enter the maximum. The number of units, spaces, budgets and visibility sets may vary. The local setup applies since \(m\ge d-|V|\ge d-T+u\ge a+u\). Zero excess is feasible pattern by pattern. The minimum exists since the attainable costs are bounded integers. Every parameter triple occurs. Let \(\CS\) be spanned by \(a+q+u\) disjoint pair differences, target the first \(a\), and give two units budgets \(q,u\). The first unit sees only its own mask, which removes one cell from each of the first \(q\) pairs.

\begin{theorem}[Exact worst-case cost of coordination]\label{prop:ties}
In every design one rule, depending only on \(D\), simultaneously satisfies
\[
 k_z-k_z^{\rm loc}\le
 \min\{m-k_z^{\rm loc},\,\dim R+q-a,\,q+u\}
 \quad\text{at every signal}.
\]
Even allowing dependence on the entire ordered pattern,
\[
 \boxed{\displaystyle\Gamma(a,u,q)=
 \begin{cases}
 q+u & u\ge1,\ q<a,\\
 0 & u=0\ \text{or}\ q=a .
 \end{cases}}
\]
\end{theorem}

\begin{proof}
\emph{A simultaneous rule.}
Let \(L_B=\CS(B)\cap E^\perp\). The restrictions \(P_E|_{\CS(B)}\) and \(P_{\CS(B)}|_E\) are adjoints, of rank \(a-q_B\). Thus
\(\CS(B)=P_{\CS(B)}E\oplus L_B\) orthogonally, and \(L_B\) has codimension \(t=r_B-q_B\) in \(E^\perp\cap\CS\).
Choose one complete flag \(G_j\) of that space, with \(\dim G_j=j\), such that
\[
 \dim(G_j\cap L_B)=\max\{0,j-r_B+q_B\}
 \quad\text{for every }B,j.
\]
For each \(B\) it suffices that the first \(t\) basis vectors project to a basis modulo \(L_B\). The intersection is then zero up to \(t\), and the sum is the whole space from \(t\) onward. Each condition excludes the zero set of a nonzero determinant polynomial. Their finite product, including the basis determinant, is nonzero somewhere over \(\RR\). Empty determinants equal one.

Set \(W_D=P_{\CS(D)}E\oplus(G_{r_D}\cap L_D)\). As \(r_D\le |D|\le T\le d-a\), the second term has dimension \(q_D\). At any signal,
\(r_D-r_V\le |D\setminus V|\le u\) and \(r_V+u\le |V|+u\le T\).
Since \(L_D\subseteq L_V\), all compatible panels lie in
\(R+(G_{r_V+u}\cap L_V)\subseteq M\). The second summand has dimension \(q+u\). Subtracting \(k_z^{\rm loc}\) gives the first assertion. In particular, the bound is strictly less than \(q+u\) if \(\dim R<a+u\). When \(q=a\), \(M\perp E\) and every further projection vanishes, so \(R=0\) and the bound gives zero. When \(u=0\), the signal determines every mask and \(k_z=a\).

\emph{A family of designs.}
Suppose \(q<a,\ u\ge1\). Write \(s=q+u,\ y=a-q-1,\ h=u-1\). Take \(N\ge2\) disjoint blocks of \(s+2\) cells with zero-sum spaces \(U_i\), each of dimension \(s+1\). Use \(q+y\) additional disjoint pairs, with their differences spanning spaces \(X,Y\) of dimensions \(q,y\), respectively. All summands have disjoint supports. Choose one cell \(p_i\) in block \(i\) and set \(v_i=P_{U_i}e_{p_i}\). Take
\[
 \CS=X\oplus Y\oplus\bigoplus_{i=1}^N U_i,\qquad
 E=X\oplus Y\oplus\Span\left\{\sum_{i=1}^N v_i\right\}.
\]
Each of \(N\) main units has budget one. Two auxiliary units have budgets \(q,h\) and see all masks. A main unit sees all except its cyclic successor and the second auxiliary. A zero-budget auxiliary may be omitted. Losses may occur anywhere. We have \(d=N(s+1)+a-1\), \(T=N+s-1\) and \(d-a-T=(N-1)s\).

Let the first auxiliary lose a fixed set \(F_0\) of one cell from each pair in \(X\), and let main unit \(i\) lose \(p_i\). Put \(D_* = F_0\cup\{p_1,\ldots,p_N\}\). Index the resulting \(N\) main signals by the hidden successor \(b\). At signal \(b\), the hidden budget is \(1+h=u\) and \(V_b=D_*\setminus\{p_b\}\).
For \(j\ne b\), any surviving \(x\in U_j\) has \(\langle x,v_j\rangle=x_{p_j}=0\). Since the \(X\) directions have also vanished, the visible projection is \(Y\oplus\Span(v_b)\), of rank \(a-q\). All further projections lie in \(Y\oplus U_b\), since coordinate losses preserve the block decomposition. The entries of \(v_b\) on its block are all nonzero. By the single-deletion identity in Proposition~\ref{prop:intersect}, zero and single further losses supply every projected axis of that block. Thus
\[
 R_b=Y\oplus U_b,\qquad \dim R_b=k_b^{\rm loc}=a+u.
\]

\emph{A lower bound for every rule.}
Keep all these masks fixed and vary the second auxiliary mask over all sets of size at most \(h\). Each resulting ordered pattern is compatible with every selected signal. The span \(\mathcal K\) of its panels over this family therefore lies in every selected compatible span and in \(\CS(D_*)\). An empty second auxiliary mask yields \(P_{\CS(D_*)}E=Y\), so \(Y\subseteq\mathcal K\).

Write \(k=\dim\mathcal K\ge a\). If \(k<a+h\), the second auxiliary can delete \(k-a+1\le h\) independent columns of a row basis of \(\mathcal K\). These columns lie outside \(D_*\). The panel for that pattern would have at most \(a-1\) dimensions. Consequently \(k\ge a+h\), and \(\mathcal K\cap Y^\perp\) contains an \(s\)-plane \(Z\), since \(a+h-y=s\).

By orthogonality, \(Z\cap(Y\oplus U_b)=Z\cap U_b\). The compatible span contains \(R_b+Z\), so \(k_b\ge a+u+s-\dim(Z\cap U_b)\). The intersections sum directly inside \(Z\). Hence
\[
 \sum_b k_b\ge N(a+u+s)-s,\qquad
 \max_b k_b\ge a+u+s-\lfloor s/N\rfloor .
\]
Taking \(N=s+1\) proves the asserted value of \(\Gamma\).

\emph{Attainment for each member of the family.}
Both bounds are attained together. Split \(s\) as evenly as possible into \(N\) nonnegative integers \(c_b\). Choose a \(c_b\)-plane \(Z_b\) in the \(s\)-dimensional part of \(U_b\) vanishing at \(p_b\). Set \(\mathcal K_0=Y\oplus\bigoplus_b Z_b\subseteq\CS(D_*)\), of dimension \(a+h\).

For each reachable union \(D\) complete \(P_{\CS(D)}E\) to an \(a\)-plane in the following space, fixing one choice per union.
\begin{enumerate}
\item If \(D_*\subseteq D\) and \(|D\setminus D_*|\le h\), use \(\mathcal K_0\cap\CS(D)\). The projection lies in \(Y\cap\CS(D)\). At most \(h\) additional constraints apply to \(\mathcal K_0\).
\item If \(D_*\setminus D=\{p_b\}\) and \(|D\setminus V_b|\le u\), use \(R_b\cap\CS(D)\). The index is unique and at most \(u\) constraints apply to \(R_b\).
\item Otherwise use \(\CS(D)\).
\end{enumerate}
For a completion of signal \(b\), either \(p_b\) is lost, consuming at least one of the \(u\) hidden slots regardless of which unit loses it, or it survives. These give the first and second cases respectively. These mutually exclusive cases assign the same panel to all tuples with the same union. The compatible span lies in \(R_b+\mathcal K_0\), giving \(k_b\le a+u+s-c_b\). Summing forces equality throughout, and \(\min_b c_b=\lfloor s/N\rfloor\) gives the optimal maximum.
\end{proof}

\subhead{Scope of the sharpness example}
For \((a,q,u,N)=(2,1,1,3)\), each separate cost is three, whereas the construction gives lengths \(4,4,5\). For \((3,1,2,4)\) it gives \(7,7,7,8\) against five separately. The fixed-\(N\) formulas concern these designs and their selected signals only. For example, with \((1,0,1,2)\) the selected maximum is three. At an empty visible mask the target is supported on all six cells, so Proposition~\ref{prop:intersect} forces all four dimensions.

\section{A sharp minimax bound for three strata}\label{sec:minimax}
Let \(M\) be an \(r\)-dimensional space of within-stratum contrasts, \(r\ge2\). In this section \(q\) denotes a stratum vector. Cross three copies with the zero-sum plane in \(\RR^3\). In the resulting \(2r\)-dimensional space
\[
 \CS=(p\otimes M)\oplus(q\otimes M),\qquad
 p=(-1,1,0)/\sqrt2,\quad q=(-1,-1,2)/\sqrt6,
\]
designate \(E=p\otimes M\). Thus we prefer differences between strata 1 and 2. Two units can each lose any one cell or none. Each sees only its own mask. Require \(r\) common scores and permit at most \(2r-1\) real summaries per unit. Let \(d_j\) range over normalized nonzero projections of the within-stratum cell axes onto \(M\), and put
\[
 c=\min_{\|w\|=1,\,w\in M}\ \max_j |\langle w,d_j\rangle|^2.
\]
The directions span \(M\), and there are finitely many, so \(0<c<1\).

\begin{theorem}[One fewer summary than the full dimension]\label{thm:geo}
The least possible maximum excess \(\Delta\) over all loss patterns is
\[
 \boxed{\displaystyle \frac{3c}{4(4-c)}} .
\]
At either unit's empty mask every optimal rule has a compatible span equal to a hyperplane with unit normal \(q\otimes w\), for a minimizing \(w\).
\end{theorem}

\begin{proof}
Fix one unit with no loss. By Proposition~\ref{prop:span} all compatible panels lie in some hyperplane \(B\) in \(\CS\). In the orthogonal coordinates above, write its unit normal as \(s=(b,v)\), \(b,v\in M\). Choose a direction \(d=d_j\) with \(y=\langle v,d\rangle^2\ge c\|v\|^2\). Set \(Q_0=\|b\|^2\) and \(x=\langle b,d\rangle^2\).

A single hidden loss in stratum 1 or 2 at this cell has a unit normal, up to sign, of the form \(n_\pm=(\pm\sqrt3\,d/2,d/2)\). Write \(H_\pm\) for its orthogonal complement in \(\CS\), \(s_\pm=P_{H_\pm}s\), \(D_\pm=\|s_\pm\|^2\) and \(N_\pm=\|P_Es_\pm\|^2\). For a panel in \(H_\pm\cap B\), the residual space in \(H_\pm\) contains \(s_\pm\). If \(D_\pm>0\), the contribution of its normalized direction to the excess is \(N_\pm/D_\pm\). Thus \(D_\pm\Delta_\pm\ge N_\pm\), also when \(D_\pm=0\).

Averaging over the signs gives
\[
 \overline N=Q_0-\tfrac{15}{16}x+\tfrac3{16}y,\qquad
 \overline D=1-\tfrac34 x-\tfrac14 y\ge\tfrac14.
\]
Indeed the component of \(P_Es_\pm\) along \(d\) is
\((\langle b,d\rangle\mp\sqrt3\langle v,d\rangle)/4\), and its perpendicular component is unchanged.

It follows that
\[
 \max_\pm\Delta_\pm\ \ge\
 \frac{16Q_0-15x+3y}{16-12x-4y}\ \ge\ \frac{3c}{16-4c}.
\]
After cross multiplication the difference in the second inequality is
\[
 16(1-c)Q_0+(240-96c)(Q_0-x)+48\bigl[y-c(1-Q_0)\bigr]\ge0.
\]

For attainment, fix a minimizing \(w\) and use \(B=(q\otimes w)^\perp\) within \(\CS\). Call a loss effective when the corresponding cell axis has nonzero projection onto \(\CS\). A unit with no effective loss sends a basis of scores on \(B\). A unit with an effective loss sends a basis on its entire surviving space. Each has dimension \(2r-1\). If both losses are effective, the collector can choose the nearest \(r\)-plane in \(H\), because \(\dim H\ge2r-2\ge r\). If neither is effective, take \(E\).

With exactly one effective loss, the collector takes the nearest \(r\)-plane in \(H\cap B\). Its dimension is at least \(2r-2\) before selecting the panel. A loss in the third stratum leaves \(E\) intact. For either of the first two strata the excess is precisely
\(3y/[4(4-y)]\) with \(y=\langle w,d_j\rangle^2\), since the projection onto \(H\cap B\) fits in \(r\) dimensions. This expression increases with \(y\), attaining the lower bound. Break ties by any deterministic basis completion.

For rigidity, equality forces \(Q_0=0\) for every hyperplane containing the empty-mask span. Taking \(d\) maximizing \(y\) then forces \(v\) to minimize the defining expression for \(c\). There are only finitely many such unit vectors. Indeed, after rescaling by \(1/\sqrt c\) they maximize squared norm over the compact polytope
\(\{z\in M:|\langle z,d_j\rangle|\le1\ \forall j\}\).
Strict convexity forces each maximizer to be a vertex. A subspace of codimension at least two has infinitely many containing hyperplanes, proving the last claim.
\end{proof}

\subhead{Computing the constant for a finite design}
Equivalently, \(c\) minimizes over hyperplanes in \(M\) the largest squared chordal point-to-set distance from the lines \(\Span(d_j)\) to lines in the hyperplane \cite{mag}. Also \(\sqrt c\) is the cosine measure of \(\{\pm d_j\}\). We use polar vertex enumeration \cite{hare}. Let \(D\) have rows \(d_j^\mathsf{T}\) in orthonormal coordinates for \(M\). At a vertex, \(r\) independent constraints are tight. For each nonsingular row selection \(I\) and each sign vector \(b\in\{-1,1\}^r\), solve \(D_I z=b\). Discard candidates with \(\|Dz\|_\infty>1\). The largest squared norm remaining is \(1/c\). This procedure also certifies ties.

\subhead{What the bound optimizes}
The comparator is allowed all observed means for the \emph{same} missing cells. Minimizing total worst loss can hide poor choices on less severe patterns. For example, two distinct effective losses can already force the plane when \(r=2\), no matter how much is stored. The excess criterion asks what could have been avoided.

The theorem concerns a cap of \(2r-1\). This coincides with the unrestricted optimum \(r+1\) only at \(r=2\). Below we also solve the lowest cap for two designs with \(r=3\). A prespecified single direction that must be measured without any alteration requires a different design whenever its support is at risk.

\subsection{A family of incomplete factorial designs}\label{sec:cross}
Consider a two-factor layout with levels \(0,\ldots,r\) on each axis. Retain the common corner \((0,0)\) and the three cells \((0,j),(j,0),(j,j)\) for each \(1\le j\le r\). Repeat the layout at three strata. It has \(3(1+3r)\) cells. A within-stratum interaction has zero row and column sums. Its \(r\) diagonal entries determine every other entry. Let \(L_j\) have value \(+1\) on \((0,0),(j,j)\), value \(-1\) on \((0,j),(j,0)\), and zeros elsewhere. These rows form a basis of \(M\).

\begin{corollary}[Rectangles sharing one corner]\label{cor:rect}
For the design above, set
\[
 g=\frac{r+2}{3(r+3)},\qquad t=\sqrt{\frac{3r}{r+2}} .
\]
The constant in Theorem~\ref{thm:geo} satisfies
\[
 c^{-1}=g\left(3r+
 \begin{cases}
 1 & r\text{ odd},\\
 \max(0,4t^2-6t) & r\text{ even}.
 \end{cases}\right)
\]
\end{corollary}
\begin{proof}
The Gram matrix is \(G=3I+\mathbf1\mathbf1^\mathsf{T}\), with inverse
\((I-\mathbf1\mathbf1^\mathsf{T}/(r+3))/3\). The squared norms of the projected cell axes are \(g\) off the common corner and \(h_0=r/(r+3)\) at that corner, from the diagonal of the row-space projector. Write a vector in the polytope of section~\ref{sec:minimax} as \(\sqrt g\sum_j x_j L_j\). Its constraints reduce to \(|x_j|\le1\) and \(|\sum_j x_j|\le t=\sqrt{h_0/g}\). Its squared norm divided by \(g\) is \(3\sum_j x_j^2+(\sum_j x_j)^2\).

Since \(1<t<2\), a vertex at which every entry is a sign has sum zero for even \(r\) and sum \(\pm1\) for odd \(r\). Otherwise all but one entry are signs, and we can reverse all signs so that the sum is \(t\). The remaining entry must be \(t-1\) in the even case and \(t-2\) in the odd case. Both types of vertices exist. Relative to a feasible all-sign vertex the change in the objective is \(4t^2-6t\) for even \(r\) and \(4(t-1)(t-2)<0\) for odd \(r\). The maximum over these vertices gives the result.
\end{proof}

At \(r=6\) both types maximize the norm. For larger even \(r\), insisting on signs alone misses the optimum. Exact enumeration of the active constraints for \(2\le r\le12\) reproduced the formula, including the tie. At \(r=2\) the three-stratum layout has 21 cells and the unique maximizing line has opposite local coefficients. Figure~1 compares these layouts. The next example identifies the 21 cells in an experimental design.

\begin{figure}[htbp]
\centering
\includegraphics[width=.99\linewidth]{layout.pdf}\par
\caption{Each rectangle has a positive diagonal and negative off-diagonal weights. Unmarked cells are outside the design. The last two columns count the maximizing lines and give the minimax excess at a cap of \(2r-1\) per unit.}
\end{figure}

\subsection{A 21-condition bench press layout}\label{sec:bench}
Supplementary Table S2 of Noteboom et al. \cite{bench} repeats seven angle and grip combinations at each of three scapular positions. The original experiment included ten athletes. Two hypothetical units illustrate an export decision on that layout. The losses below are constructed. We do not assume any such loss occurred in the experiment.

\begin{table}[htbp]
\centering
\caption{The three middle columns regroup the original condition IDs from \href{https://doi.org/10.3389/fphys.2024.1393235.s001}{Supplementary Table S2} of Noteboom et al.~\cite{bench} (2024). These IDs remain licensed under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}. Grip is in bi-acromial widths. The derived signed weights \(L\) and \(R\) form two angle-by-grip differences of differences.}
\small
\begin{tabular}{@{}ccrrrrr@{}}
\toprule
Abduction & Grip & Neutral & Retracted & Released & \(L\) & \(R\)\\
\midrule
\(45^\circ\)&1   &1&8&15& 1&0\\
\(45^\circ\)&1.5 &2&9&16&-1&0\\
\(70^\circ\)&1   &3&10&17&-1&0\\
\(70^\circ\)&1.5 &4&11&18&1&1\\
\(70^\circ\)&2   &5&12&19&0&-1\\
\(90^\circ\)&1.5 &6&13&20&0&-1\\
\(90^\circ\)&2   &7&14&21&0&1\\
\bottomrule
\end{tabular}
\end{table}

The seven cells form a connected row--column graph. Their lower-order rank is five, so each stratum has two independent contrasts with zero row and column sums. To remove the angle-by-grip surface common to the three strata, the three local vectors must also sum to zero. Thus \(d=4\). In the order used for the computation, \(K\) has rows \(A,B,C,D'\), given by \(L,R\) at retracted minus neutral, followed by \(L,R\) at released minus neutral. Here \(A,B,C,D'\) denote weight vectors, including when only a combination is observable.

\subhead{Two units at risk of one loss each}
Every cell is vulnerable, \(T=2\), \(h=0\) and we request \(a=2\). Suppose the first unit loses ID 4 and the second loses ID 11. A combination \(x_1A+x_2B+x_3C+x_4D'\) must obey \(x_1+x_2+x_3+x_4=0\) at the first unit and \(x_1+x_2=0\) at the second. The local rule produces the following forms, evaluated separately on each unit's own observed means.

\begin{table}[htbp]
\centering
\caption{Each unit evaluates only scores available from its own observations.}
\small
\begin{tabular}{@{}lccccc@{}}
\toprule
 & Score 1 & Score 2 & Score 3 & Recover \(A-B\) & Recover \(C-D'\)\\
\midrule
Unit 1 & \(A-B\) & \(A-C\) & \(A-D'\) & \(z_1\) & \(z_3-z_2\)\\
Unit 2 & \(A-B\) & \(C\) & \(D'\) & \(z_1\) & \(z_2-z_3\)\\
\bottomrule
\end{tabular}
\end{table}

\par\medskip Keeping only the first two scores in each row leaves just \(A-B\) in common. Three are necessary with local information for the guarantee over all allowed completions. If both masks are shared first, each unit sends the two target scores directly. For this pattern they compare changes in the six-cell perimeter \(L-R\) across scapular positions.

\subsection{The optimal three-score rule on the 21 cells}\label{sec:eval}
Take \(M=\Span(L,R)\) and \(E=\Span(A,B)\) for Table~1. Every nonzero vector of \(M\) has at least four nonzero entries. Every nonzero vector of \(\CS\) uses at least two strata. Thus any two such vectors share a stratum and, there, a cell. Proposition~\ref{prop:intersect} therefore requires four scores at an empty local mask for zero excess. Three suffice after a local loss by retaining the surviving space. The worst-case budget is therefore four.

\subhead{Computing the optimal hyperplane}
The Gram matrix of \(L,R\) has diagonal 4 and off-diagonal 1. In the orthonormal basis proportional to \(L+R,L-R\), the distinct normalized projected cell directions, up to sign, are
\[
 (1,0),\qquad (\sqrt{3/8},\sqrt{5/8}),\qquad
 (\sqrt{3/8},-\sqrt{5/8}).
\]
For a unit vector \((x,y)\) the largest absolute inner product is the larger of
\(|x|\) and \(\sqrt{3/8}|x|+\sqrt{5/8}|y|\).
If \(|x|>\sqrt{5/8}\) the first term suffices. On \(0\le |x|\le\sqrt{5/8}\) the second expression is concave in \(|x|\), with minimum only at zero by its endpoint values. Hence \(c=5/8\), and the minimizing line is \(L-R\).

At an empty mask the unique optimal \emph{space} therefore uses \(A,B\) and \(q\otimes(L+R)\). The third score may equivalently be \(C+D'\). With a loss, save all three local directions. At collection follow Theorem~\ref{thm:geo}. Two distinct missing IDs can impose the same constraint. When both units have a loss, use the full common space to project the target even in this case.

\begin{table}[htbp]
\centering
\caption{Exact results for the \(22^2=484\) ordered pairs of masks. The zero-excess column counts pairs. These counts are not probabilities.}
\small
\begin{tabular}{@{}lrrr@{}}
\toprule
Rule with at most three scores & Max.\ excess & Zero excess & Max.\ total loss\\
\midrule
Ordered basis \(A,B,C,D'\) & \(1/4\) & 418 & \(3/2\)\\
Same exports, nearest if both lost a cell & \(1/4\) & 456 & \(3/2\)\\
Minimax rule & \(5/36\) & 460 & \(3/2\)\\
\bottomrule
\end{tabular}
\end{table}

Compared with the first rule, excess fell in 54 pairs, rose in 12 and was unchanged in 418. Against the second rule, which isolates the choice of the third score, the counts are 16, 12 and 456. In Figure~2, losing only ID 1 raises excess from \(1/84\) to \(5/36\), whereas losing only ID 5 lowers it from \(1/4\) to \(5/36\). In 114 pairs the projected target has rank one and any second direction is a completion. The worst total loss stays unchanged. For example, losses 8 and 12 force the panel \(\Span(C,D')\). The surviving stratum direction has absolute inner product \(1/2\) with the target stratum direction, giving total loss \(2(1-1/4)=3/2\) and zero excess under every rule. Counts in Table~3 assign equal weight to labels. Interpreting a fraction of these pairs as a probability requires a specified distribution.
\begin{figure}[htbp]
\centering
\includegraphics[width=.98\linewidth]{excess.pdf}\par
\caption{One unit loses a single cell in stratum 1 or 2. For IDs 15--21 both rules have zero excess. The horizontal scale measures squared chordal loss.}
\end{figure}

\section{What the smallest feasible cap forces}\label{sec:flag}
Take a general \(d\)-dimensional \(\CS\), two units, \(a\ge2\), \(d\ge a+2\), all cells vulnerable and at most one loss per unit. Each unit sees only its own mask. Write \(n=\Span(P_{\CS}e_j)\) for the line removed by loss of \(j\), and \(n=0\) for no effective loss. Let \(\mathcal N\) collect these spaces including zero. Set \(m=d-a-1\) and \(A(X)=\operatorname{tr}(P_EP_X)\). We call the orthogonal complement in \(\CS\) of a compatible span its kernel. The compatible span is defined by the requested panels, even when the encoder is nonlinear.

\begin{theorem}[Reduction to two nested subspaces]\label{thm:flag}
At cap \(a+1\) every feasible rule has a common \((m-1)\)-plane \(Z\) contained in every kernel at both units. For \(n\not\subseteq Z\) the kernel must be \(Z+n\). The least worst excess equals the minimum, over \(Z\subset U\subset\CS\) of dimensions \(m-1,m\), of
\[
 \max\left\{ A(U),\
 \max_{n\in\mathcal N}\{A(U+n)-A(n)\},\
 \max_{n,n'\in\mathcal N}\{A(Z+n+n')-A(n+n')\}\right\}.
\]
\end{theorem}
\begin{proof}
Each kernel has dimension \(m\) by Theorem~\ref{thm:main} and contains its lost line. Each family spans \(\CS\), as the projected cell axes span it. Kernels from opposite units meet in at least \(m-1\) dimensions, since together they annihilate an \(a\)-plane. Two on the same side thus meet in at least \(m-2\) dimensions by intersecting each with one opposite kernel. Equality would force every opposite kernel to be spanned by its two intersections and hence to lie in a fixed sum of dimension \(m+2<d\). This contradicts spanning. The inclusion in the sum is the distance-two case of the usual Grassmann geodesic property (compare \cite{geo}, (D2)).

The argument so far converts the cross-family constraint into a clique. For \(m>1\) the remaining step is the classical star or top property of Grassmann graphs \cite[Section~2]{pankov}. For distinct kernels \(B,C\), put \(Z=B\cap C\). Any other kernel contains \(Z\) or lies in \(B+C\), since two distinct intersections of dimension \(m-1\) span it. A kernel outside \(B+C\) exists and meets that sum exactly in \(Z\). A kernel inside missing \(Z\) would meet the outside one in at most \(m-2\) dimensions. This proves the common inclusion, also immediate for \(m=1\).

For a sum of kernels \(X\) the best panel in \(X^\perp\) has excess \(A(X)-A(n+n')\) by section~\ref{sec:metric}. Let \(U\) be the first unit's empty-mask kernel. With two empty masks \(X\supseteq U\). With that first mask empty and the other removing \(n\), \(X\supseteq U+n\). In general \(X\supseteq Z+n+n'\). Monotonicity of \(A\) gives the three lower bounds. Conversely both units can exclude \(U\) if \(n\subseteq Z\), and \(Z+n\) otherwise. Their sum has dimension at most \(m+1\). Send a basis on each complement and take a nearest \(a\)-plane in the intersection. With two, one or zero uses of \(U\) the respective terms bound the excess. The panel families form a compact product of Grassmannians subject to closed rank constraints by Proposition~\ref{prop:span}. The continuous worst excess attains its minimum there. Extracting \(Z,U\) from a minimizing family gives an attaining flag by the two bounds.
\end{proof}

\subhead{Why the structural conclusion needs two contrasts}
For \(a=1\), arrange four disjoint pair differences in a \(2\times2\) array. A loss in pair \((i,j)\) makes the first unit exclude row \(i\), the second column \(j\), each using its own loss label. Default to the first row or column on an empty mask. Every pattern leaves one common direction. Varying the other mask spans both retained directions, so the kernels really are the excluded rows and columns. They have no common line although \(m=2\).

\subhead{A sign bound for use with the reduction}
In the setting of section~\ref{sec:minimax}, take two patterns whose unavailable spaces are \(\{(\pm\sqrt3\,d/2,d/2):d\in L\}\) for a common \(L\subseteq M\). If a unit vector \((b,z)\) annihilates both reported panels, set \(Q_0=\|b\|^2,\ x=\|P_L b\|^2,\ y=\|P_L z\|^2\). Applying the projection calculation in Theorem~\ref{thm:geo} along an orthonormal basis of \(L\) and averaging gives
\[
 \max_\pm\Delta_\pm\ \ge\ \frac{16Q_0-15x+3y}{16-12x-4y}
 \ \ge\ f(t):=\frac{3t}{4(4-t)}\qquad
 \text{if }0\le t\le1,\quad y\ge t(1-Q_0).
\]
We use this with one missing axis and with two axes lost in a common stratum. For \(t<1\), equality requires \(Q_0=0\).

\section{Two rank-three designs}\label{sec:examples}

\subsection{Three orthogonal local directions}\label{sec:disjoint}
Return to section~\ref{sec:minimax}. A simple example uses three disjoint pairs of cells within a stratum, with one difference per pair. This gives 18 cells in all. The four-score problem below uses two orthogonal vectors with large minimum entries. For a related sign argument on square matrices see \cite[Proposition~2.1]{flat}.

\begin{theorem}[Three disjoint pairs]\label{thm:three}
Suppose that the normalized nonzero local directions are precisely three
orthogonal lines. With \(r=3\), the minimax excess at caps four, five and
six per unit is respectively \(9/52,3/44,0\).
\end{theorem}
\begin{proof}
For cap four use Theorem~\ref{thm:flag}. Denote by \(N_0\)
the kernel at the first unit's empty mask. If its projection on the
second summand \(q\otimes M\) has rank below two, the all-empty pattern
has loss at least one, since a pure target direction is excluded.
Otherwise let \(v\) be a unit vector in the projected common line \(Z\)
and \(w\) a unit normal to the projected plane \(N_0\), both in \(M\).
In particular \(v\perp w\).

Use the sign bound above. Take the first mask empty and lose one axis on the other unit, or lose two distinct axes in the same stratum, one per unit.
For a single axis \(e_j\), lift the unit vector along
\(P_{w^\perp}e_j\) to \(N_0\), then normalize the lift.
This gives \(t=1-w_j^2\) whenever the projection is nonzero.
For the complementary pair of axes take the unit vector along
\(Z\), giving \(t=1-v_j^2\).
Put \(a=\min_j\{v_j^2,w_j^2\}\).
If \(a>0\), two of the three products \(v_jw_j\) have the same sign.
The sum of their absolute values is at least \(2a\), and equals
the remaining absolute product, at most \(1-2a\).
Hence \(a\le1/4\), including when \(a=0\). The lower bound is
\(f(3/4)=9/52\).

For attainment set
\[
 v=(1/2,1/2,1/\sqrt{2}),\qquad
 w=(1/2,1/2,-1/\sqrt{2}),\qquad Z=q\otimes\operatorname{span}(v).
\]
Use the same kernels at both units. With no effective loss take
\(N_0=q\otimes w^\perp\). With effective loss normal \(n\)
take \(N_n=Z+\operatorname{span}(n)\).
Transmit a basis of the kernel's orthogonal complement.
Choose a nearest three-plane in the intersection of the two transmitted
spaces, whose dimension is at least three as both kernels contain \(Z\).

Call a loss in either of the first two strata active. An empty mask
paired with an active loss on axis \(j\) gives excess \(f(1-w_j^2)\).
This follows by restricting the normal to the available shared
coordinates \(E\oplus (q\otimes\operatorname{span}(w))\), where it
has squared norm \((3+w_j^2)/4\) and target component of squared norm
\(3/4\). Two active losses on distinct axes \(j,k\) give
\(f(v_j^2+v_k^2)\), by projecting \(q\otimes v\) away from their
orthogonal normals. The signs can differ. Repeating an active normal
gives \(f(v_j^2)\). A third-stratum loss at \(j\) and an active loss at
\(k\ne j\) give \(f(v_k^2/(1-v_j^2))\) by deleting the \(j\) component
of \(v\) first. The argument here is at most \(v_j^2+v_k^2\).
Nonparallel losses on the same axis remove both coordinate components
there and give zero excess. Patterns containing no active loss
also give zero. Every argument of \(f\) is thus at most \(3/4\).
For cap five, Theorem~\ref{thm:geo} applies with \(c=1/3\)
by equalizing three squared coordinates. For cap six the whole
surviving space is available.
\end{proof}

\subsection{Three rectangles sharing a corner}\label{sec:threecorner}
The design of section~\ref{sec:cross} with \(r=3\) has 30 cells. Here the local directions are not orthogonal. We first define an algebraic number for the sharp bound.

Write \(L_i\) for the three rectangle rows and \(d_i\) for the projected unit directions, with \(d_0\) the common corner and \(d_i\) oriented positively at the private diagonal of rectangle \(i\). Set \(w=\sqrt6\), \(s=2/11\), \(d=1/3\) and
\[
 S(y)=\tfrac13\sum_i y_i^2-\tfrac1{18}(\sum_i y_i)^2.
\]
For \(y=(-a,t,c)\), set \(x=(c-a)/3-t/6\), \(z=(a+c)/\sqrt6\). Then
\[
 S=x^2+z^2+t^2/4,\quad
 N=s(1-s)x^2+d(1-d)z^2,\quad D=S-sx^2-dz^2.
\]
Define \(u\) by the root of
\[
 F(u)=\left[3(S-1)D-4(3S+1)N\right]_{(a,t,c)=(2,u,u+w)}
\]
in \((3.606,3.607)\). Here \(F\) is strictly increasing on that interval and its endpoint signs are negative and positive. Put \(R=S(-2,u,u+w)\) and \(T=3(R-1)/[4(3R+1)]\). The signs can be certified by bounding the monomials in \(u\) separately over the interval, with exact coefficients in \(\mathbb Q(\sqrt6)\). In particular
\(14.62<R<14.64\) and \(0.227<T<0.228\).

\begin{theorem}[Three rectangles]\label{thm:corner}
At caps four, five and six, the minimax excess is respectively \(T\), \(27/364\) and zero, with \(0.2277230034580<T<0.2277230034581\). At cap four every optimum has the same common excluded line up to permutation of rectangles.
\end{theorem}
\begin{proof}
Suppose the worst excess is at most \(T\). Let \((b,v)\) span the common excluded line from Theorem~\ref{thm:flag}. Write \(Q=\|b\|^2\), \(y_i=\langle v,L_i\rangle\). Inverting the Gram matrix gives \(\|v\|^2=S(y)\). Scale the line so that
\[
 S(y)+Q/3=R.
\]
For any pair of losses and corresponding surviving space \(H\),
\(\|P_E P_H(b,v)\|^2-T\|P_H(b,v)\|^2\le0\).
If the residual vector is nonzero it is an omitted direction, and a zero vector gives equality.

\subhead{Two losses in a common stratum}
Take two distinct local directions, both lost in the first or both in the second stratum. If \(\ell\) is a unit normal to their plane in \(M\), averaging the last inequality over the two strata and multiplying by 16 gives
\[
 (3+4T)\langle v,\ell\rangle^2
 \ge (3-12T)(S+Q/3)+(15-12T)\langle b,\ell\rangle^2
 \ge 3+4T.
\]
Indeed the computation in Theorem~\ref{thm:geo} applies on the plane with squared projection lengths replacing the one-dimensional terms. The six normal lines are generated by \(L_i/2\) and \((L_i-L_j)/\sqrt6\). Hence \(|y_i|\ge2\), \(|y_i-y_j|\ge\sqrt6\). Permute and negate the vector if necessary. The entries are now ordered and either all positive or of the form \((-a,t,c)\) with \(a,t\ge2\), \(c\ge t+\sqrt6\).

\subhead{Two losses in opposite strata}
For distinct directions \(d_i,d_j\) let \(\rho=\langle d_i,d_j\rangle\). The sum and difference of their two opposite-stratum normals are orthogonal. Their normalized components along the second factor of the decomposition \(E\oplus E^\perp\) have directions and squared lengths
\[
 h_\pm=\frac{d_i\pm d_j}{\sqrt{2\pm2\rho}},\qquad
 \lambda_\pm=\frac{1\pm\rho}{4\mp2\rho}.
\]
Their first components point along \(h_\mp\). In each two-coordinate block the normal has components \((\pm\sqrt{1-\lambda},\sqrt{\lambda})\) along its first and second directions. The surviving unit vector has squared target length \(\lambda\). Hence the contribution to \(\|P_EP_H(b,v)\|^2-T\|P_H(b,v)\|^2\) is \(\lambda-T\) times the squared coordinate along that survivor. Averaging over exchange of strata cancels cross terms. Along each paired direction the coefficient on the squared first component of the forbidden vector is \(\lambda_\pm(\lambda_\pm-T)\), while the coefficient for the unpaired first component is \(1-T\). Thus a necessary condition is
\[
 \sum_{\sigma\in\{+,-\}}\lambda_\sigma(1-\lambda_\sigma+T)
 \langle v,h_\sigma\rangle^2-TS-\epsilon(R-S)\le0,\qquad
 \epsilon=3\max_{\sigma}\big[\lambda_\sigma(T-\lambda_\sigma)\big]_+ .
\]
The factor 3 comes from \(Q=3(R-S)\), and \(\epsilon\le3T^2/4<T\).

If all entries are positive, use \(i=0,j=3\), so \(\rho=1/\sqrt5\). The ordering and separation imply
\[
 \langle v,d_0\rangle=\tfrac{\sqrt2}{6}\sum y_i
 \ge\tfrac{\sqrt2}{6}(6+3\sqrt6),\quad
 \langle v,d_3\rangle=\tfrac{6y_3-\sum y_i}{\sqrt{90}}
 \ge \tfrac{6+9\sqrt6}{\sqrt{90}} .
\]
Consequently \(\langle v,h_+\rangle>7/2\). Since \(0.465<\lambda_+<0.467\), the positive term from \(h_+\) alone exceeds \(TR\), a contradiction.

For mixed signs take \(i=1,j=3\), giving \(\rho=-1/5\) and \(\lambda_+=s,\lambda_-=d\). The squared inner products are \(x^2,z^2\) as defined above. Write \(k=T-3s(T-s)\), \(\alpha=s(1-s+T)-k\), \(\gamma=d(1-d+T)-k\). We require
\[
 J(a,t,c)=\alpha x^2+\gamma z^2-kt^2/4-(T-k)R\le0.
\]
Both \(S\) and \(J\) increase strictly in \(a,c\) for fixed \(t\). Indeed \(|x|\le(a+c)/3\), so either partial derivative is at least \((a+c)/9\) for \(S\) and \((3\gamma-2|\alpha|)(a+c)/9\) for \(J\), with \(-0.013<\alpha<-0.012\) and \(0.095<\gamma<0.096\).
Since \(S\le R\) and \(S(-2,t,t+w)\) increases for \(t\ge2\), we have \(2\le t\le u\).
The quadratic \(J(2,t,t+w)\) has second derivative below \(-0.069\), value above \(0.087\) at \(t=2\), and value zero at \(t=u\) by \(F(u)=0\). Concavity forces \(t=u\). Strict monotonicity then gives \(a=2\), \(c=u+w\), whence \(S=R\) and \(b=0\). For the opposite pair \(d_1,d_3\) we now have \(D>0\) and \(N/D=T\), so at least that much excess is forced. This proves the lower bound and identifies the common line up to sign and permutation.

\subhead{A matching export rule}
Take \(y_*=(-2,u,u+w)^\mathsf{T}\), \(\langle v_*,L_i\rangle=(y_*)_i\), and
\[
 z_0=4L_1-3L_2+\frac{8+3u}{u+w}L_3,\quad
 Z=q\otimes\Span(v_*),\qquad U=q\otimes z_0^\perp .
\]
Here \(z_0^\perp\) is taken in \(M\), and \(\langle v_*,z_0\rangle=0\). Use the rule of Theorem~\ref{thm:flag}. None of the twelve lost lines lies in \(Z\). With no losses the excess is zero. With one loss it is zero in the third stratum and
\(f(1-|\langle z_0/\|z_0\|,d_j\rangle|^2)<0.169\)
otherwise, by restricting the lost normal to \(U^\perp\). With two losses the only extra excluded direction in \(H\) is \(P_H(q\otimes v_*)\).

\subhead{Finite verification in the rectangle basis}
Use the unnormalized stratum vectors \((-1,1,0)\), \((-1,-1,2)\) and the rectangle basis, so the metric and its target part are
\(B=\operatorname{diag}(2G,6G)\), \(B_E=\operatorname{diag}(2G,0)\).
Write \(b_0=\mathbf1^\mathsf{T}\) and \(b_i=e_i^\mathsf{T}\) for \(i=1,2,3\). The twelve distinct restrictions on coefficients are
\[
 (-b_i,-b_i),\qquad (b_i,-b_i),\qquad (0,2b_i),\qquad 0\le i\le3.
\]
For each of the 78 unordered pairs with repetition, stack distinct rows in \(L\). Compute
\[
 P=I-B^{-1}L^\mathsf{T}(LB^{-1}L^\mathsf{T})^{-1}L,\qquad
 h=P\binom{0}{G^{-1}y_*},\quad N_h=h^\mathsf{T}B_E h,\quad D_h=h^\mathsf{T}Bh.
\]
Then \(D_h>0\) and the excess is \(N_h/D_h\). The following checks specify the arithmetic for replicating the bound. Work over \(\mathbb Q(\sqrt6)[u]\). For the six pairs listed below, the remainder of
\(3(R-1)D_h-4(3R+1)N_h\) modulo \(F\) vanishes. For all others \(N_h/D_h<0.218\). To check strict inequalities evaluate expanded polynomials by interval Horner arithmetic on
\[
 3.6060164292513999<u<3.6060164292514000,
\]
using consecutive multiples of \(10^{-24}\) bracketing \(\sqrt6\) by integer squaring. The endpoint signs isolate the same root. The upper certificate uses \(\Phi=-F\).

The ties within either of the first two strata have local index sets \(\{0,1\},\{2,3\}\). Between strata 1 and 2 they have indices \((1,3),(3,1)\) in stratum order. This proves attainment at cap four. For cap five use Corollary~\ref{cor:rect} with \(c=9/25\). Six scores allow the full surviving space.
\end{proof}

\subsection{What one more summary buys}\label{sec:buy}
The two rank-three designs have identical dimension and loss budgets. Both require four summaries to guarantee three common contrasts. Their optimal losses differ at each intermediate budget. The shared corner couples the directions of otherwise separate rectangles. Figure~3 shows which pairs attain the maximum in the shared-corner design.

\begin{figure}[ht]
\centering
\includegraphics[width=.91\linewidth]{matrix.pdf}
\caption{Excess for the four-score construction in Theorem~\ref{thm:corner}. Rows and columns give the first and second units' loss types. Index 0 denotes the common corner and indices 1--3 denote the three private groups of cells. Each private group has three labels. The first row and column denote no loss at the respective unit. The 12 highlighted entries represent 84 of the 961 ordered label pairs. The diagram counts possible patterns without assigning probabilities.}
\end{figure}

\subhead{Choosing a budget}
In the 30-cell example, if the analyst allows at most \(0.10\) additional squared chordal loss, five summaries are necessary and sufficient. At a tolerance of \(0.07\), six are necessary. The 18-cell example already meets the latter tolerance with five. These illustrative tolerances have no intrinsic physiological meaning. At zero excess, the reported contrasts can still differ from the intended ones because of the missing cells.

\section{Order sensitivity and interpretation}\label{sec:order}

\subsection{Reconstruction on observed longitudinal data}\label{sec:data}
We used the public \texttt{nlme} Glucose table \cite{glucose}. Each of six subjects has rows at 63 combinations of meal time and sampling time. The six-by-eleven grid has three structural gaps. Of 378 registered responses, two are missing, one each in two profiles. We treated both factors as categorical and did not add rows. The row and column indicators on the connected layout have rank \(6+11-1=16\), giving dimension 47. The 61 shared cells support 45 interaction directions.

To test the guarantee from Theorem~\ref{thm:main} we allowed \emph{each} unit to lose up to one cell, so \(47-6=41\) is guaranteed. We fixed the cell order, zero-margin null-space basis and panel rule before computing any scores, after seeing the masks. Cells are ordered by meal time from 2 a.m., then by sampling time. We obtain the interaction basis by solving the margin equations with leftmost pivots and listing free columns in order. The four complete profiles precede the two incomplete ones in the illustrative sequential order. This ordering makes no claim about data collection. The comparison is retrospective.

\begin{table}[htbp]
\centering
\caption{Shared rank is the dimension of the intersection of recoverable interaction spaces on the observed masks. Target rank intersects that space again with the chosen 41-plane. Counts exclude masks and conventions.}
\small
\begin{tabular}{@{}lrrr@{}}
\toprule
Saved information & Total numbers & Shared rank & Target rank\\
\midrule
All observed values &376&45&41\\
All local interaction scores &280&45&41\\
First 41 locally feasible directions &246&39&39\\
Ordered rule, own mask &276&44&41\\
Ordered rule, current and earlier masks &261&41&41\\
Ordered rule, all masks &246&41&41\\
\bottomrule
\end{tabular}
\end{table}

\begin{samepage}
For the displayed order the local truncations span only 39 shared directions. A different decoder cannot recover the two missing dimensions from those messages. The comparison is order-sensitive. Moving the two missing cells to the end and \emph{recomputing} the null-space basis gives shared rank 41 and recovers the original 41-plane. Merely permuting coordinate labels leaves rank 39. Rebuilding the basis here uses knowledge of both losses.
\par\end{samepage}

\subhead{Sensitivity over other masks}
Fix four complete units and let each of the remaining two lose at most one cell. For any ordered row basis let \(F_a\) be its first \(a\)-plane. Truncating each local list to its first \(a\) feasible rows gives common space exactly \(F_a\cap\CS(D)\). A complete unit limits the intersection to \(F_a\), and every local list contains all of \(F_a\) that survives its own mask. Thus the shared rank is
\[
 a-\rank K_{1:a,D}.
\]
For any fixed order two independent columns of the first 41 rows can be lost. Both orders tested above yield ranks \(39,40,41\) on \(3190,857,49\) of the \(64^2\) ordered pairs, respectively. These are counts for two specified bases in a restricted family. The worst rank 39 holds for every fixed basis in that family. The guarantee in Table~4 instead allows all six units to lose a cell.

\begin{samepage}
\subhead{Costs in context}
The local guarantee uses 276 numbers, saving only 4 of 280 local interaction scores (1.43\%). Coordinating on all masks before export uses 246. A single local mask has 64 possibilities here and 22 in the bench press design, requiring six and five bits, respectively, in a fixed-length description. These are sizes of individual descriptions, excluding routing and replication. If an advance exchange is feasible, its cost can be small relative to one additional score, especially for curves on a common grid. The dimensions in Theorem~\ref{thm:main} measure an information constraint at the time of export. They do not measure network traffic or establish a practical advantage over retaining the observations.
\par\end{samepage}

\subhead{Using the recorded responses}
We reconstructed the 41 scores for each of \(6\cdot2^5=192\) choices of a unit and the other masks visible to it. All 7,872 values agreed exactly with direct calculation using rational arithmetic on the recorded decimal strings. Across the original and orthonormalized implementations, maximum absolute discrepancy after conversion to the original score coordinates was below \(3\cdot10^{-14}\) in binary64 and \(2\cdot10^{-6}\) in binary32 on the tested system. The checks share observations and targets. They test numerical recovery, with no interpretation of concentration levels, missingness mechanisms or treatment effects.

\subsection{Interpretation and limitations}
A fixed contrast requires protecting every cell on its support. Otherwise specify the admissible space, order and mask rule in advance, and report the realized weights and projected rank. The minimax rule can increase the loss for some masks. It incorporates neither loss frequencies nor sampling error. It cannot correct missingness bias or estimate a physiological effect.

Theorem~\ref{thm:main} assumes common vulnerability and separate budgets allowing all combinations. Theorems~\ref{thm:geo} and~\ref{thm:flag} concern two units and equal cell scaling. For four rectangles sharing a corner we leave budgets five and six unresolved.

\subhead{Data and computational checks}
Automated checks covered 405,984 local cases across five configurations and the two orders in section~\ref{sec:data}. Separate implementations tested Theorem~\ref{prop:ties} by rational projection on loss unions and integer elimination on ordered masks, including overlaps. The 21 condition IDs in Table~1 come from Supplementary Table S2 of Noteboom et al.~\cite{bench}. The computations used aggregate patterns and, for the numerical example, the public \href{https://vincentarelbundock.github.io/Rdatasets/csv/nlme/Glucose.csv}{Glucose data} \cite{glucose}. This preprint includes no scripts, data files, individual responses or identifiers.

\clearpage
\section*{Disclosure on AI Use}
AI wrote most of this paper, including the proofs and code. OpenAI ChatGPT, working with Codex, led the work and contributed to the model, theorem statements, constructions, literature comparisons, analysis and figures. It generated and ran the computational checks. Google Gemini identified a false converse and an order-sensitive comparison in an earlier draft. It also reviewed the coordination argument, suggested clarifications and derived the pointwise bound using the local optimum. ChatGPT with Codex developed and revised the proofs and performed further automated checks. These automated checks do not constitute human peer review. No claim is made that a human has checked or understood any part of this work.


\begin{thebibliography}{99}
\interlinepenalty=10000

\bibitem{byar} {\sc D.~P. Byar, L.~S. Freedman, and A.~M. Herzberg}, \emph{Identifying which sets of parameters are simultaneously estimable in an incomplete factorial design}, The Statistician, 44 (1995), pp.~451--456, \doi{10.2307/2348894}.
\bibitem{lenth} {\sc R.~V. Lenth}, \emph{Estimability tools for package developers}, R J., 7 (2015), pp.~195--199, \doi{10.32614/RJ-2015-016}.
\bibitem{robust} {\sc R. Fontana, F. Rapallo, and H.~P. Wynn}, \emph{Circuits for robust designs}, Statist. Papers, 63 (2022), pp.~1537--1560, \doi{10.1007/s00362-021-01285-6}.
\bibitem{luo} {\sc Z.-Q. Luo and J.~N. Tsitsiklis}, \emph{Data fusion with minimal communication}, IEEE Trans. Inform. Theory, 40 (1994), pp.~1551--1563, \doi{10.1109/18.333867}.
\bibitem{hirsch} {\sc M.~D. Hirsch}, \emph{Topological approaches toward proving lower bounds in computer science}, Topology Proc., 17 (1992), pp.~351--369, \href{https://topology.nipissingu.ca/tp/reprints/v17/tp17027.pdf\#page=18}{Theorem 4.1 and Corollary 4.2, p.~367}.
\bibitem{char} {\sc N. Charpenay, M. Le Treust, and A. Roumy}, \emph{Side information design in zero-error coding for computing}, Entropy, 26 (2024), 338, \doi{10.3390/e26040338}.
\bibitem{lalitha} {\sc V. Lalitha, N. Prakash, K. Vinodh, P.~V. Kumar, and S.~S. Pradhan}, \emph{Linear coding schemes for the distributed computation of subspaces}, IEEE J. Sel. Areas Commun., 31 (2013), pp.~678--690, \doi{10.1109/JSAC.2013.130406}.
\bibitem{zero} {\sc M. Abroshan, A. Gohari, and S. Jaggi}, \emph{Zero error coordination}, in 2015 IEEE Information Theory Workshop (ITW), 2015, pp.~202--206, \doi{10.1109/ITWF.2015.7360763}.
\bibitem{tao} {\sc T. Tao}, \emph{Hilbert's Fifth Problem and Related Topics}, Grad. Stud. Math. 153, American Mathematical Society, Providence, RI, 2014, \href{https://terrytao.wordpress.com/wp-content/uploads/2014/11/gsm-153.pdf\#page=126}{Corollary 1.6.3, p.~115}.
\bibitem{chs} {\sc J.~H. Conway, R.~H. Hardin, and N.~J.~A. Sloane}, \emph{Packing lines, planes, etc.: Packings in Grassmannian spaces}, Experiment. Math., 5 (1996), pp.~139--159, \doi{10.1080/10586458.1996.10504585}.
\bibitem{ye} {\sc K. Ye and L.-H. Lim}, \emph{Schubert varieties and distances between subspaces of different dimensions}, SIAM J. Matrix Anal. Appl., 37 (2016), pp.~1176--1197, \doi{10.1137/15M1054201}.
\bibitem{mag} {\sc T. Marrinan, P.-A. Absil, and N. Gillis}, \emph{On a minimum enclosing ball of a collection of linear subspaces}, Linear Algebra Appl., 625 (2021), pp.~248--278, \doi{10.1016/j.laa.2021.05.006}.
\bibitem{holmes} {\sc R.~B. Holmes and V.~I. Paulsen}, \emph{Optimal frames for erasures}, Linear Algebra Appl., 377 (2004), pp.~31--51, \doi{10.1016/j.laa.2003.07.012}.
\bibitem{fusion} {\sc G. Kutyniok, A. Pezeshki, R. Calderbank, and T. Liu}, \emph{Robust dimension reduction, fusion frames, and Grassmannian packings}, Appl. Comput. Harmon. Anal., 26 (2009), pp.~64--76, \doi{10.1016/j.acha.2008.03.001}.
\bibitem{phase} {\sc R. Balan, P. Casazza, and D. Edidin}, \emph{On signal reconstruction without phase}, Appl. Comput. Harmon. Anal., 20 (2006), pp.~345--356, \doi{10.1016/j.acha.2005.07.001}.
\bibitem{hare} {\sc W. Hare and S. Sun}, \emph{On the computation of cosine measures in high dimensions}, EURO J. Comput. Optim., 14 (2026), 100143, \doi{10.1016/j.ejco.2026.100143}.
\bibitem{bench} {\sc L. Noteboom, I. Belli, M.~J.~M. Hoozemans, A. Seth, H.~E.~J. Veeger, and F.~C.~T. Van Der Helm}, \emph{Effects of bench press technique variations on musculoskeletal shoulder loads and potential injury risk}, Front. Physiol., 15 (2024), 1393235, \doi{10.3389/fphys.2024.1393235}. Supplementary Table S2, \doi{10.3389/fphys.2024.1393235.s001}. The original condition IDs regrouped in Table~1 remain licensed under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.
\bibitem{geo} {\sc M. Pankov, K. Petelczyc, and M. \'Zynel}, \emph{Automorphisms and some geodesic properties of ortho-Grassmann graphs}, Electron. J. Combin., 28 (2021), P4.49, \doi{10.37236/10294}.
\bibitem{pankov} {\sc M. Pankov}, \emph{Isometric embeddings of Johnson graphs in Grassmann graphs}, J. Algebraic Combin., 33 (2011), pp.~555--570, \doi{10.1007/s10801-010-0258-0}.
\bibitem{flat} {\sc P. Jaming and M. Matolcsi}, \emph{On the existence of flat orthogonal matrices}, Acta Math. Hungar., 147 (2015), pp.~179--188, \doi{10.1007/s10474-015-0517-6}.
\bibitem{glucose} {\sc J. Pinheiro, D. Bates, and R Core Team}, \emph{nlme: Linear and Nonlinear Mixed Effects Models}, R package, versions 3.1-168 and 3.1-173, \href{https://stat.ethz.ch/R-manual/R-patched/library/nlme/html/Glucose.html}{Glucose levels over time}, \doi{10.32614/CRAN.package.nlme}. The package credits D. Hand and M. Crowder, \emph{Practical Longitudinal Data Analysis}, Chapman and Hall, London, 1996.
\end{thebibliography}
\end{document}